\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amssymb,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage[hidelinks,pdfusetitle]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{mainthm}{Theorem}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\newcommand{\N}{\mathbb{N}}
\newcommand{\lean}[1]{{\ttfamily\begingroup\def\_{\textunderscore\allowbreak}#1\endgroup}}
\newcommand{\slot}[1]{\mathsf{#1}}

\title{Tetris clearing with only O pieces is NP-complete}
\author{David R. Jones}
\email{davidrjones77@gmail.com}
\date{December 2026}

\begin{document}

\begin{abstract}
We prove that deciding whether a given sequence of $2\times2$ squares (O pieces)
can clear a given Tetris board is NP-complete. This resolves the remaining
single-tetromino clearing question of the MIT Hardness Group. In our reduction
from monotone SAT, each clause has a target at the bottom of the board.
The order in which two rows of a variable disappear determines which sign
of that variable can give access to a target. Every clearing play induces
a satisfying assignment, and each satisfying assignment gives an explicit play.
The reduction also gives NP-hardness for eventual clearing and for variants
of the spawn and loss rules. The NP-completeness theorem is formalized in
Lean~4 from the definitions of the game and of Turing machines, including the
polynomial running times of the reduction and of a verifier. The NP-hardness of the
source problem, 3-SAT, comes from an existing formal proof of the Cook--Levin theorem.
\end{abstract}

\maketitle

\section{Introduction}

In Tetris, pieces fall one at a time into a rectangular board; the player moves each piece left, right and down, and
rotates it, until it locks, and every row that becomes full is removed. The offline problem gives the player the initial board and the entire
sequence in advance. The early hardness results of Demaine, Hohenberger
and Liben-Nowell \cite{DHL03} and of Breukelaar, Hoogeboom and Kosters
\cite{BHK03} were combined in \cite{BDHHKL04}. \emph{Tetris clearing} asks
whether the player can place every piece so that the board ends empty.
It is NP-complete \cite{BDHHKL04}, even with only eight columns or only
four rows \cite{ACDDHLS20}. Under the Super Rotation System, the MIT
Hardness Group proved NP-hardness first for any pair of piece types
\cite{MDHL24} and then for each single tetromino type except the O piece
\cite{MBDHL26}. This remaining piece is a $2\times2$ square whose shape
is unchanged by rotation. The group named the complexity of clearing and of survival with only O pieces as the main
open problems for tetromino types \cite[\S10]{MBDHL26}; for clearing they considered membership in P plausible, and
noted that row clearing stands in the way of a proof. Ishibashi, Yoshinaka and Shinohara \cite{IYS26} proved that
survival with only O pieces is NP-complete; clearing was left open.

\begin{mainthm}
Tetris clearing is NP-complete when every piece of the sequence is an O piece.
\end{mainthm}

The hardness comes from a reduction from monotone SAT (Section~\ref{sec:construction}): for a monotone formula $\varphi$
with $n$ variables and $m$ clauses we construct a board $B_\varphi$ of width $8m+3$ and height $8n+5$ and a number
$N_\varphi$ such that $\varphi$ is satisfiable if and only if some placement of $N_\varphi$ O pieces empties
$B_\varphi$ (Theorem~\ref{thm:reduction}). The same reduction proves NP-hardness for clearing after some number of
pieces, for a valid fixed spawn column, and for the more permissive lock
predicates specified below (Theorem~\ref{thm:variants}). It does not cover the ``hard drops only'' variant, in which a piece cannot move
sideways once it starts falling; our play slides pieces sideways deep inside the board.

\subsection*{Method}
All pieces are O pieces and the board has odd width. A row that starts empty can only ever receive pairs of
horizontally adjacent cells, so it is never full and never cleared; hence a play that empties the board never
places a cell in such a row, and every piece fills two cells in each of two original rows. In our construction, the initially empty
cells of each playfield row come in \emph{slots}, pairs of columns starting at an even column, and every piece
fills one slot in each of its two rows (Lemma~\ref{lem:slots}). Inside one slot, a piece rests on the rows below it, which forces the rows in which the slot
is open to be filled in prescribed pairs (Lemma~\ref{lem:twin}). These two facts make the board rigid enough to read
off an assignment. Each clause owns a compartment whose target, at the bottom of the board, is covered by the
blocks of rows of all the variables. A piece can reach the target only by passing through the block of a variable
of the clause, after the rows of the block below its entry point have been cleared; for a positive clause this is
possible only if a certain row of the block cleared before another, and for a negative clause only if they cleared
in the other order (Section~\ref{sec:soundness}). Conversely, a satisfying assignment gives an explicit play that
clears the blocks from the bottom up (Section~\ref{sec:completeness}). Intermediate row clears are essential to the
construction: no target can be reached until rows above it have cleared.

\subsection*{Formalization}
The theorem above has been formalized in Lean~4 \cite{Lean4} with Mathlib \cite{Mathlib20}, with no unproved
statements (Section~\ref{sec:lean}). The formal theorem says that the explicit problem of Section~\ref{sec:model}, for
arbitrary rectangular boards, is NP-complete for polynomial-time deterministic one-tape Turing machines. It uses the
library \emph{lean-np-complete} of Hoshino \cite{Hoshino26}, which contains a proof of the Cook--Levin theorem
\cite{Cook71,Levin73} and of the NP-hardness of 3-SAT. Theorem~\ref{thm:variants}, the size bounds and the certificate
characterization behind Proposition~\ref{prop:np} are formalized as well.

\subsection*{Earlier work}
Hoogeboom and Kosters \cite[Theorem~2]{HK04} considered an initially
empty board of width ten, with drop positions specified by a regular
language and no player intervention. Their proof for O pieces observes
that clearing forces fixed column pairs. Lemma~\ref{lem:slots} uses
the same principle for our initially occupied boards with lateral moves.
Abrahamsen and Stade \cite{AS26} proved hardness of packing unit squares
in simple polygons. Scaling gives the corresponding result for
$2\times2$ squares. Ishibashi, Yoshinaka and Shinohara \cite{IYS26}
adapted the packing construction to O-only survival, with no row clears.
Pei \cite{Pei26a,Pei26b} studies boards of height three and two with
several types of pieces. We are unaware of a previous resolution of the
O-only clearing problem.

\subsection*{Organization}
Section~\ref{sec:model} defines the game and Section~\ref{sec:construction} the reduction. Section~\ref{sec:facts}
proves the structural lemmas, Section~\ref{sec:soundness} soundness and Section~\ref{sec:completeness}
completeness. Section~\ref{sec:np} proves membership in NP and the robustness statement, Section~\ref{sec:lean}
describes the formalization and Section~\ref{sec:open} lists open problems.

\section{The game}\label{sec:model}

We specialize the movement rules of the MIT Hardness Group \cite[\S1]{MBDHL26}
to O pieces, with the following explicit spawn and loss conventions.
We take the playfield as an explicit grid and the sequence as an explicit
list of $N$ pieces, equivalently $N$ in unary. A
\emph{board} has a width $W$ and a playfield height $H$. Its cells are the pairs $(c,r)$ with column $0\le c<W$ and
row $r\ge0$, counted from the bottom; finitely many cells are filled, all in rows below $H$. The two rows $H$ and
$H+1$ above the playfield are the \emph{spawn rows}.

An O piece at \emph{position} $(x,y)$ occupies the cells $x,x+1$ of the rows $y,y+1$. The position is \emph{free} if
$x,y\in\N$ (including zero), $x+1<W$, $y+1<H+2$ and its four cells are empty. The \emph{reachable} positions are the smallest set that contains
every free position $(x,H)$ in the spawn rows and is closed under moving one cell left, right or down into a free
position. A \emph{lock} at $(x,y)$ is a reachable position such that $y=0$ or $(x,y-1)$ is not free, and such that
$y+1<H$: the piece cannot move down, and it lies inside the playfield. Placing a piece at a lock fills its four
cells; then every full row is removed and the rows above it move down. A \emph{play} of $N$ pieces is a sequence of
$N$ locks, each on the board left by the previous one. The board can be \emph{cleared with $N$ pieces} if some play
of $N$ pieces leaves it with no filled cell.

\begin{remark}\label{rem:model}
The player may move a piece sideways any number of times before each step down, even while the piece is supported. A blocked attempt to move down causes the lock
\cite[\S1]{MBDHL26}, \cite[\S2.1]{IYS26}. We allow a spawn at any column; since the spawn rows are always empty, this is
equivalent to a valid fixed spawn column. A lock with a cell above the playfield loses. Theorem~\ref{thm:variants} describes which changes preserve the reduction.
\end{remark}

\section{The reduction}\label{sec:construction}

A clause is \emph{positive} if all its literals are positive and \emph{negative} if all are negative; a CNF formula is
\emph{monotone} if every clause is positive or negative. Monotone SAT, the satisfiability problem for monotone
formulas, is NP-complete \cite{Gold78}, \cite[LO2]{GJ79}. To see the reduction from CNF satisfiability, for each variable $x$ occurring negatively, replace all occurrences of
$\neg x$ by a single fresh variable $x'$. Adding the clauses $x\lor x'$ and $\neg x\lor\neg x'$ then turns any CNF formula into a monotone one that is
satisfiable exactly when the original one is. We may assume that there is at least one clause and that every clause
is nonempty.

Let $\varphi$ be a monotone formula with variables $0,\dots,n-1$ and clauses $C_0,\dots,C_{m-1}$, $m\ge1$. The board
$B_\varphi$ has width $W=8m+3$ and height $H=8n+5$. A \emph{slot} is a pair of columns $x,x+1$ with $x$ even, named
by $x$. Clause $C_k$ owns the eight columns $8k,\dots,8k+7$, its \emph{compartment}, with the slots
\[
\slot A=8k,\qquad \slot X=8k+2\ \text{(positive clause)},\qquad \slot B=8k+2,\ \slot X=8k+4\ \text{(negative clause)};
\]
the columns $8k+6$ and $8k+7$ are filled in every playfield row. The slot $\slot Z=8m$ follows the last compartment, and the
last column $8m+2$ is filled in every playfield row. A playfield cell is empty exactly when it lies in a slot that is \emph{open} in its
row, and the open slots are as follows, from the bottom:
\begin{itemize}
\item row $0$, the \emph{anchor}: $\slot Z$;
\item rows $1$ and $2$, the \emph{target rows}: $\slot X$ of every clause;
\item rows $3+8v+j$ for $0\le j<8$, the \emph{block} of variable $v$, with \emph{local rows} $j$: $\slot A$ of every
clause, and in each clause containing $v$ the slots of Table~\ref{tab:block};
\item row $3+8n$, the \emph{lower cap}: $\slot A$ of every clause;
\item row $4+8n$, the \emph{upper cap}: $\slot A$ of every clause, and $\slot Z$.
\end{itemize}

\begin{table}[ht]
\centering
\begin{tabular}{@{}ccc@{}}
\toprule
local rows & positive clause containing $v$ & negative clause containing $v$\\
\midrule
$0$ & --- & --- \\
$1,2$ & --- & $\slot B$, $\slot X$\\
$3$ & --- & --- \\
$4,5$ & $\slot X$ & --- \\
$6,7$ & --- & $\slot B$\\
\bottomrule
\end{tabular}
\caption{Additional open slots in the block of $v$, besides $\slot A$; a clause not containing $v$ has none.}
\label{tab:block}
\end{table}

Let $N_\varphi$ be the number of empty playfield cells divided by four. With $P$ and $Q$ the numbers of occurrences of
variables in positive and in negative clauses,
\[
N_\varphi=1+2m+4nm+P+3Q.
\]
Here each variable is counted only once per clause, even if repeated.
Indeed, the two openings at $\slot Z$ require one piece in total,
the targets and caps account for $2m$, and the $\slot A$ slots of
the blocks contribute $4nm$. The table accounts for the remaining
$P+3Q$. In a positive compartment columns $8k+4,8k+5$ are also filled throughout. No playfield row is full or empty.
For the running-time analysis, first discard unused variables and index the rest consecutively. For a formula
of size $s=n+m+\text{(number of literals)}$, both dimensions are
$O(s)$, and the board area and unary sequence length are $O(s^2)$.
Each cell can be determined by scanning the formula, so the construction
takes polynomial time.

We name rows by their index in $B_\varphi$ throughout a play, whatever row clears do to their positions, and call a
row \emph{alive} while it has not been removed. Removal deletes a row from the stack and keeps the order of the
others, so the two rows of any lock are consecutive in the current stack, which also includes
the empty rows supplied from above.
A cell of an original row is \emph{filled} if it was filled initially or a piece covered it.

\begin{theorem}\label{thm:reduction}
Let $\varphi$ be a monotone formula with at least one clause, all clauses nonempty. Then $\varphi$ is satisfiable if
and only if $B_\varphi$ can be cleared with $N_\varphi$ O pieces. Moreover, if $B_\varphi$ can be cleared with any
number of O pieces, then $\varphi$ is satisfiable.
\end{theorem}

Soundness is proved in Section~\ref{sec:soundness} and completeness in Section~\ref{sec:completeness}.

\section{Structure of a clearing play}\label{sec:facts}

Fix a play of $B_\varphi$ that ends with an empty board. Every original row is removed at some point, so each of its
empty cells is covered before then.

\begin{lemma}\label{lem:fresh}
Every lock of the play covers two cells in each of two original rows.
\end{lemma}

\begin{proof}
Suppose a lock places cells in a row above all alive original rows, a \emph{fresh} row. Every filled cell of a fresh row was
covered by a piece, and a piece covers two horizontally adjacent cells of each row it meets; so the number of filled
cells of a fresh row is even, and since $W$ is odd the row is never full. It is never removed, and the board never
becomes empty.
\end{proof}

\begin{lemma}[slots]\label{lem:slots}
Every lock of the play lies at an even column: it fills one slot in each of its two rows.
\end{lemma}

\begin{proof}
Consider an original row. Its empty cells form a union of slots, that is, of disjoint pairs $\{2i,2i+1\}$, and by
Lemma~\ref{lem:fresh} the pieces covering them cover disjoint pairs $\{x,x+1\}$ of horizontally adjacent cells of
this row and nothing else in it. A maximal run of empty cells starts at an even column and has even length; covering
it by disjoint pairs from the left forces every pair to start at an even column. Every lock covers cells of two
original rows, so its column is even.
\end{proof}

So each lock fills one slot $s$ in two alive rows $a<b$ that are consecutive among the alive rows, and it rests on
the next alive row below $a$ (or on the floor), whose cells in the columns of $s$ are not both empty.

\begin{lemma}[twin lemma]\label{lem:twin}
Let $s$ be a slot, and suppose that the rows in which $s$ is open are partitioned into pairs of originally consecutive
rows, called \emph{mates}. Then every lock at $s$ fills a pair of mates.
\end{lemma}

\begin{proof}
Consider the first lock at $s$ in two rows $a<b$ that are not mates. Before it, every lock at $s$ filled a pair of
mates, so the mates of $a$ and of $b$ still have $s$ empty, and they are alive, since a row with an empty cell is not
removed. If $a$ were the lower member of its pair, its mate $a+1$ would be alive, so the next alive row above $a$
would be $a+1$; but that row is $b$, which is not the mate of $a$. So $a$ is the upper member, and its mate $a-1$ is the alive row directly below $a$, with $s$ empty; the piece could
move down, and it is not a lock.
\end{proof}

In $B_\varphi$ the openings of every slot except $\slot Z$ are partitioned into consecutive pairs: for $\slot A$, the
local rows $(0,1),(2,3),(4,5),(6,7)$ of every block and the two caps; for $\slot X$, the two target rows, and the
local rows $(4,5)$ or $(1,2)$ of each occurrence; for $\slot B$, the local rows $(1,2)$ and $(6,7)$ of each negative
occurrence. The slot $\slot Z$ is open only in the anchor and the upper cap. By these two unique openings for $\slot Z$ and Lemma~\ref{lem:twin}
for the other slots, every lock fills a designated pair. Thus the two target rows of a clause are filled at $\slot X$ by a single
piece, the \emph{hit} of the clause, and the only lock at $\slot Z$ fills the anchor and the upper cap together.

\begin{lemma}[cap]\label{lem:cap}
The upper cap stays alive as long as some row between the anchor and the upper cap is alive. In particular, it is
alive when any clause is hit.
\end{lemma}

\begin{proof}
The upper cap is removed only after $\slot Z$ is filled in it, which happens at a single lock covering the anchor and
the upper cap, rows that must then be consecutive among the alive rows. At a hit the target rows are alive.
\end{proof}

\section{Soundness}\label{sec:soundness}

Fix a play that empties $B_\varphi$, and a clause $C_k$. At its hit, the piece fills the slot $\slot X$ of the two
target rows. Inside the compartment the target rows have only $\slot X$ open, so the last move into the hit is a move
down from the position one level higher, which occupies target row $2$ and the next alive row $r$ above it. By
Lemma~\ref{lem:cap}, $r$ exists. It has $\slot X$ empty, so it lies strictly below
the upper cap, which is filled there. The only rows other than the
target rows with $\slot X$ open are the local rows of occurrences of variables of $C_k$, so $r$ lies in the block of a
variable $v$ of $C_k$. Every row between target row $2$ and $r$ has been removed. If $r$ were the upper member of its
pair, its mate would be such a row, with $\slot X$ filled, and by Lemma~\ref{lem:twin} the same piece would have filled
$\slot X$ in $r$. So $r$ is the lower member, and for the same reason its mate has $\slot X$ empty and is alive.

\begin{lemma}[positive reader]\label{lem:readpos}
If $C_k$ is positive, then at its hit the local row $2$ of the block of $v$ is removed and the local row $5$ is alive.
\end{lemma}

\begin{proof}
The row $r$ is local row $4$, with its mate $5$ alive, and local row $2$ lies between the target rows and $r$.
\end{proof}

\begin{lemma}[negative reader]\label{lem:readneg}
If $C_k$ is negative, then at its hit the local rows $3,4,5$ of the block of $v$ are removed and the local row $2$ is
alive.
\end{lemma}

\begin{proof}
Here $r$ is local row $1$, and its mate, local row $2$, is alive. Local row $0$ lies between target row $2$ and $r$,
so it has been removed; its $\slot A$ was filled, and by Lemma~\ref{lem:twin} by the same piece that filled $\slot A$
in local row $1$. Moves never go up, so the positions of the piece at any one level form a single stretch of
sideways moves, entered by a move down. At the level of target row $2$ and local row $1$, the piece is in slot
$\slot X$ and cannot move sideways, since target row $2$ has only $\slot X$ open in the compartment; so it came down
from slot $\slot X$ at the level of local rows $1$ and $2$. At that level $\slot A$ of local row $1$ is filled, so the
stretch that ends at $\slot X$ stays in the columns $8k+2,\dots,8k+5$ of $\slot B$ and $\slot X$, between the filled
$\slot A$ and the wall. It began with a move down from the level of local row $2$ and the next alive row $u$ above it,
in these columns. If one of the local rows $3,4,5$ were alive, $u$ would be the lowest of them; but these rows have
$\slot B$ and $\slot X$ filled, a contradiction.
\end{proof}

\begin{proposition}\label{prop:sound}
If $B_\varphi$ can be cleared with some number of O pieces, then $\varphi$ is satisfiable.
\end{proposition}

\begin{proof}
Fix a play that empties the board. Let $a(v)$ be true if at some time of the play the local row $2$ of the block of
$v$ is removed while its local row $5$ is alive, and false otherwise. Every clause is hit. If a positive clause is
hit through $v$, then $a(v)$ is true by Lemma~\ref{lem:readpos}. If a negative clause is hit through $v$ at time $t$,
then at time $t$ the local row $5$ is removed and row $2$ is alive, by Lemma~\ref{lem:readneg}. Rows are never
restored, so at any time when row $5$ is alive, which is before $t$, row $2$ is also alive; hence $a(v)$ is false.
In both cases the clause contains a literal made true by $a$.
\end{proof}

\section{Completeness}\label{sec:completeness}

Fix a satisfying assignment $a$. The play processes the blocks from the bottom up, then fills the caps, and ends with
one piece in $\slot Z$. When the block of $v$ is processed, all earlier blocks are removed, later blocks and the caps
are untouched, and the two shared target rows survive together until the last hit. In those rows exactly the unhit clauses still have $\slot X$ open. The base immediately below the block is target row $2$ or the anchor, with $\slot A$ filled in every compartment and $\slot B$ filled in every negative compartment. We use three kinds of moves, all inside one compartment.

\begin{itemize}
\item \emph{Advancing $\slot A$ through local row $j$}: in every compartment, drop pieces straight down $\slot A$
into the local pairs up to $j$, in order; each rests on the row below its pair, whose $\slot A$ is filled or closed.
\item \emph{A placement via $\slot A$}: descend in $\slot A$ to a level where the slots between $\slot A$ and the
destination are empty in both rows, slide sideways along that level, and lock, or continue down where stated.
\item \emph{A hit}: from a pair of rows directly above the targets with $\slot X$ empty in both, descend in $\slot X$ to the target rows of a clause not
yet hit; the piece rests on the anchor. After a hit the target rows of the clause
are filled at $\slot X$, or have been removed.
\end{itemize}

\noindent\emph{Block of a true variable $v$.}
\begin{enumerate}
\item For every negative clause containing $v$: fill $\slot X$, then $\slot B$, at local rows $(1,2)$ via $\slot A$,
resting on local row $0$; then fill $\slot B$ at $(6,7)$ via $\slot A$, resting on local row $5$.
\item Advance $\slot A$ through local row $3$. Local rows $0$ to $3$ are now full and removed.
\item For every positive clause containing $v$: if it has not been hit, slide from $\slot A$ to $\slot X$ at local
rows $(4,5)$ and descend to hit it. Then fill $\slot X$ at $(4,5)$ via $\slot A$; it rests on the target rows or the
anchor, whose $\slot X$ is filled or closed.
\item Advance $\slot A$ through local row $7$. The whole block is removed.
\end{enumerate}

\noindent\emph{Block of a false variable $v$.}
\begin{enumerate}
\item For every positive clause containing $v$: fill $\slot X$ at local rows $(4,5)$ via $\slot A$, resting on local
row $3$.
\item Advance $\slot A$ through local row $5$. Local rows $0,3,4,5$ are removed; local rows $1,2$ survive if some
negative clause contains $v$.
\item For every negative clause containing $v$: if it has not been hit, descend in $\slot A$ to local rows $(6,7)$,
slide to $\slot B$, descend in $\slot B$ to local rows $(1,2)$, slide to $\slot X$, and descend to hit it. Then fill
$\slot X$ at $(1,2)$ by the same route, stopping at $(1,2)$; fill $\slot B$ at $(1,2)$ by the route through $(6,7)$
and $\slot B$; and fill $\slot B$ at $(6,7)$ via $\slot A$.
\item Advance $\slot A$ through local row $7$. The whole block is removed.
\end{enumerate}

\begin{proposition}\label{prop:complete}
If $\varphi$ is satisfiable, then $B_\varphi$ can be cleared with $N_\varphi$ O pieces.
\end{proposition}

\begin{proof}
Here are the access and support checks. Before each advance the unfilled
part of each $\slot A$ is open to the top. The next $\slot A$ pair
rests either on an earlier filled pair or on the base of the block.
When rows disappear this support is replaced by the next filled row
below. For the side placements in step~1 the stated support rows are
still present, and filling the farther slot first preserves the route
to the nearer one.

In a true block, rows $(4,5)$ still have $\slot A$ open during step~3
and are immediately above the base. In a false block, each unprocessed
negative occurrence keeps $(1,2)$ alive, and $(6,7)$ still have
$\slot A$ open. Local rows $(1,2)$ and $(6,7)$ are then consecutive
pairs with no intervening row. The piece can turn from $\slot A$ to
$\slot B$ in the upper pair, descend in $\slot B$ and turn to $\slot X$
in the lower pair. A hit leaves the same approach available. In either
case the subsequent $\slot X$ placement rests on the previously filled
target or on the anchor if the target rows have cleared. In the false
block the lower $\slot B$ placement rests on the base, and the upper one
on the lower one or on the base if $(1,2)$ have cleared. The remaining
$\slot A$ placements remove all surviving rows of the block, restoring
the invariant for the next block.

A positive clause is
hit at the latest in the block of its first variable that is true, and a negative clause in the block of its first
variable that is false. After the last block every clause has been hit and every target row removed. Advancing
$\slot A$ through the two caps removes the lower cap and leaves the anchor directly below the upper cap, each with
only $\slot Z$ empty; one piece dropped straight down $\slot Z$ fills both, and the board is empty. Each piece fills
four empty cells, so the play uses $N_\varphi$ pieces, and none locks outside the playfield.
\end{proof}

The verification of every move in this play is carried out in the formalization (Section~\ref{sec:lean}), lock by
lock, in terms of which slots of which rows are filled.

\begin{proof}[Proof of Theorem~\ref{thm:reduction}]
Propositions~\ref{prop:sound} and~\ref{prop:complete}.
\end{proof}

\section{Membership in NP and variants of the rules}\label{sec:np}

\begin{proposition}\label{prop:np}
Tetris clearing with only O pieces is in NP.
\end{proposition}

\begin{proof}
A board can be cleared with $N$ pieces if and only if some list of $N$ positions, each inside the $W\times H$
playfield, is a play that ends with an empty board. Given the list, each position is checked to be a lock by computing
the reachable positions: the free positions of the $W\times(H+2)$ grid reached from the spawn rows by repeated
rounds of single moves, at most $W(H+2)$ rounds. Then the piece is placed and the full rows are removed. This takes
time polynomial in $W$, $H$ and $N$. The grid and piece list are explicit. The certificate needs
$O(N\log(WH+2))$ bits. Even with linear scans for set membership,
each round takes polynomial time since the sets contain at most
$W(H+2)$ positions.
\end{proof}

Together with Theorem~\ref{thm:reduction} and the NP-hardness of monotone SAT, this proves the theorem of the
introduction.

The proof of Lemma~\ref{lem:fresh} gives more. Let a \emph{spawn rule} be a set of columns at which a piece may
appear in the spawn rows, and a \emph{loss rule} a condition on the board and the position under which a lock is
allowed.

\begin{theorem}\label{thm:variants}
For a formula as in Theorem~\ref{thm:reduction}, let $S$ be a spawn rule containing a column $x_0$ with $x_0+1<W$. Assume that on every board of any height $h$ the lock predicate accepts every $(x,y)$ with $y+1<h$. Keep the movement region, the blocked-down
requirement and row deletion unchanged. Under these rules, $B_\varphi$ can be cleared with $N_\varphi$ pieces if and only if
$\varphi$ is satisfiable, and the same holds with ``some number of pieces'' in place of $N_\varphi$.
\end{theorem}

\begin{proof}
A play under our rules is a play under the new ones: its positions inside the playfield are reachable from $x_0$
through the empty spawn rows, and its locks are allowed. Conversely, in a play under the new rules that empties the
board, the argument of Lemma~\ref{lem:fresh} shows that no lock places a cell in a fresh row, in particular none in
the spawn rows or above the stack of original rows; so every lock lies inside the playfield, and every position it
reaches is reachable under our rules. Theorem~\ref{thm:reduction} finishes the proof.
\end{proof}

For example, one may permit locks partly in the spawn rows or remove the
extra lock restriction altogether, within the same movement region.
The equivalences imply NP-hardness for these variants and for eventual
clearing. Proposition~\ref{prop:np} concerns the stated game with an
explicit sequence. It does not establish NP membership for arbitrary
lock predicates or for an unspecified number of pieces.

\begin{corollary}\label{cor:padding}
For any fixed $k\ge 1$, O-only clearing with an explicit sequence remains
NP-complete when the top $k$ playfield rows are initially empty.
\end{corollary}

\begin{proof}
Add $k$ empty rows above the upper cap and raise the spawn rows by $k$.
A clearing play on the original board extends by descending through
the extra space. Conversely, odd width ensures that no initially empty
row or fresh row can be touched by a lock in a clearing play. Each
trajectory therefore passes through the original spawn level before
locking. Start it there and keep its remaining moves. Induction over
the locks recovers the original play. Membership follows from
Proposition~\ref{prop:np}.
\end{proof}

The MIT Hardness Group \cite[Theorem~1]{MBDHL26} gives an algorithm
for eventual clearing with $1\times k$ pieces when the height is at least
$2k-1$ and the top $k-1$ rows are initially empty.

\section{Formalization}\label{sec:lean}

The formalization is in Lean~4 (version 4.36.0) with Mathlib, in the repository
\url{https://github.com/davidrjones77/tetris-o-clearing-np-hard}. There are no proof placeholders or project-specific
axioms: the theorems use only propositional extensionality, classical choice and quotient soundness.
Table~\ref{tab:lean} lists the main declarations, in the namespace \lean{OClearing}. Some intermediate lemmas are
specialized to the cases needed in the proof.

\subsection*{The formal statement}
An \emph{instance} consists of a width $W$, a height $H$, a list of $H$ rows, each a set of filled columns below $W$,
and a number $N$; no other condition is imposed. It is encoded as the bit string
\[
0^W\,1\;0^H\,1\;b_{0,0}\,b_{0,1}\cdots b_{H-1,W-1}\;0^N\,1,
\]
where $b_{r,c}=1$ if the cell $(c,r)$ is filled. So the board and the sequence of pieces are explicit, and the encoding
is proved to be injective. There are two forms of the final theorem.
\begin{itemize}
\item \lean{oClearing\_NPComplete}: the set of instances that can be cleared with exactly $N$ pieces is NP-complete
under this encoding.
\item \lean{oClearing\_language\_NPComplete}: the set of bit strings that encode such an instance is NP-complete.
Strings that encode no instance are not in this set.
\end{itemize}

The complexity classes are those of the library \cite{Hoshino26}. A function is computable in polynomial time if a
deterministic one-tape Turing machine with finitely many states computes it, with a number of steps bounded by a
polynomial in the length of the input string. A problem is in NP if it has certificates of polynomially bounded length
that such a machine checks, and it is NP-hard if every problem in NP has a many-one reduction to it that such a
machine computes. The NP-hardness of 3-SAT is proved in the library, so the final theorem has no hypotheses.

\subsection*{The formal reduction}
The formal proof starts from 3-SAT. Given a formula in the variables $x_0,\dots,x_{n-1}$, it constructs a monotone
formula in $2n+2$ variables $y_0,\dots,y_{2n+1}$, where $y_{2i}$ stands for $x_i$ and $y_{2i+1}$ for $\neg x_i$. Each
clause becomes a positive clause, and for each $i\le n$ the clauses $y_{2i}\lor y_{2i+1}$ and
$\neg y_{2i}\lor\neg y_{2i+1}$ are added. The unused pair $i=n$ ensures that the result has a clause and a variable
for every input, including the empty formula. Theorem~\ref{thm:reduction}
then applies. To bound the running time, the formalization shows that each bit of the encoded output is given by a
fixed expression in the bits of the input, built from arithmetic, comparisons and loops of polynomial length.
A small compiler, proved correct with polynomial bounds, turns such expressions into programs that the library
converts to Turing machines.

\subsection*{The formal verifier}
The formal verifier uses longer certificates than the proof of Proposition~\ref{prop:np}.
A certificate records the initial board and the board after each piece. For each piece it also lists sets
$R_0,\ldots,R_{W(H+2)}$ of positions. The verifier requires $R_0=\varnothing$. Each position in $R_{k+1}$
must already belong to $R_k$, be a legal spawn, or follow by one legal move from a position in $R_k$.
These sets may omit reachable positions. The last set for each piece must contain a legal lock that
produces the next board after full rows are removed. The verifier also checks that the first board is
the input board and the last is empty. These checks use bounded quantifiers and counting, so the same
compiler applies. The formalization proves that the verifier accepts some certificate of polynomial length exactly
when the instance can be cleared. It proves the characterization by lists of lock positions separately.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.48\textwidth}>{\raggedright\arraybackslash}p{0.46\textwidth}@{}}
\toprule
Lean name & Content \\
\midrule
\lean{Board.Reach}, \lean{Board.Lock}, \lean{Board.place}, \lean{Clearable} & The game (Section~\ref{sec:model})\\
\lean{MCNF.Sat}, \lean{MCNF.WF}, \lean{MCNF.board}, \lean{MCNF.count} & $\varphi$, $B_\varphi$, $N_\varphi$
(Section~\ref{sec:construction})\\
\lean{LPlays.first\_lock\_labelled} & Lemma~\ref{lem:fresh}\\
\lean{pairs\_even}, \lean{LPlays.first\_lock\_even} & Lemma~\ref{lem:slots}\\
\lean{LBoard.twin} & Lemma~\ref{lem:twin}\\
\lean{MCNF.cap\_alive} & Lemma~\ref{lem:cap} while target row 1 survives\\
\lean{MCNF.reader\_pos}, \lean{MCNF.reader\_neg} & Row 2 versus row 5 in Lemmas~\ref{lem:readpos} and~\ref{lem:readneg}\\
\lean{MCNF.sound\_of\_clearable} & Proposition~\ref{prop:sound}\\
\lean{MCNF.blockT}, \lean{MCNF.blockF}, \lean{MCNF.caps}, \lean{MCNF.final\_Z}, \lean{complete} &
Proposition~\ref{prop:complete}\\
\lean{reduction}, \lean{reduction\_eventual} & Theorem~\ref{thm:reduction}\\
\lean{reductionV}, \lean{MCNF.clearableV\_iff} & Theorem~\ref{thm:variants}\\
\lean{MCNF.size\_bounds} & Size of $B_\varphi$ and $N_\varphi$\\
\lean{Board.mem\_reachSet}, \lean{checkPlay}, \lean{clearable\_iff\_check} & Certificate equivalence in Proposition~\ref{prop:np}\\
\lean{Instance}, \lean{Instance.encode}, \lean{Instance.encode\_injective} & Instances and their encoding\\
\lean{translate\_sat}, \lean{reduce\_correct} & From 3-SAT to monotone SAT and to O-clearing\\
\lean{threeSAT\_to\_oClearing}, \lean{oClearing\_NPHard} & Polynomial-time reduction, NP-hardness\\
\lean{clearable\_iff\_tab}, \lean{oClearing\_inNP} & The verifier's certificates, membership in NP\\
\lean{eventual\_NPHard}, \lean{variant\_NPHard}, \lean{variant\_eventual\_NPHard} & NP-hardness of eventual clearing and under the rules of Theorem~\ref{thm:variants}\\
\lean{MCNF.clearable\_raise\_iff}, \lean{topFree\_NPComplete} & Corollary~\ref{cor:padding}\\
\lean{oClearing\_NPComplete}, \lean{oClearing\_language\_NPComplete} & The theorem of the introduction\\
\bottomrule
\end{tabular}
\caption{Main statements of the formalization.}\label{tab:lean}
\end{table}

\subsection*{Checking the proof}
The soundness proof follows Sections~\ref{sec:facts} and~\ref{sec:soundness}, with the rows of the board labelled by
their original index so that removals can be tracked. The completeness proof describes a board during the play by
which slots of which original rows are filled, and checks each lock of Section~\ref{sec:completeness} as a route of
drops, slides and descents ending on a supporting row.

The NP-hardness of eventual clearing, where the input is a board alone, and of clearing under the rules of
Theorem~\ref{thm:variants} is formalized in the same model of computation. There the spawn rule may depend on the
width of the board and must contain a valid column for every width $W\ge19$; the boards of the formal reduction have at
least this width. Corollary~\ref{cor:padding} is formalized as NP-completeness of the problem on the instances whose top $k$
playfield rows are empty, for every fixed $k$.

\subsection*{Reproducibility}
The repository pins Lean~4.36.0, Mathlib~4.36.0 and \emph{lean-np-complete}~0.9.0 \cite{Hoshino26}.
The README gives the build and verification commands. Nanoda~0.4.17, an independent type checker,
verified all 28,862 declarations in the combined export of the 21 results in \lean{CheckAxioms.lean},
including the Cook--Levin proof. The export of \lean{oClearing\_NPComplete} alone contains
28,716 declarations including its dependencies.

\section{Open problems}\label{sec:open}

\begin{question}
Is Tetris clearing with only O pieces NP-hard in the ``hard drops only'' model, in which a piece moves sideways only
above the board before it is dropped? Our play slides pieces sideways at the level of rows deep inside the board.
\end{question}

\begin{question}
What is the complexity of clearing with only O pieces on boards of bounded width? The reduction uses width $8m+3$.
\end{question}

\section*{Acknowledgements}
The results, proofs, Lean formalization and text were developed with substantial assistance from AI systems, mainly
Claude (Anthropic); the reduction was first proposed by Codex (OpenAI, GPT-6.3 Astra). The formal NP-completeness
theorem builds on the library lean-np-complete of Takashi Hoshino. The author directed the work,
had it checked by independent tools, and is responsible for
its content.

\end{document}